\pdfoutput=1
\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{184D63}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Noise sensitivity of large Ising clusters and dense O(1) loops},
pdfauthor={Yan Ru Pei},
pdfkeywords={Ising model, loop O(1) model, triangular lattice, noise sensitivity, random-cluster model, quenched convergence}}

\newcommand{\CLE}{\mathrm{CLE}}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\title{\bfseries Noise sensitivity of large Ising clusters\\ and dense \(O(1)\) loops}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\newcommand{\releaseDOI}{\\[2pt]\small\href{https://doi.org/10.5281/zenodo.25768515}{\nolinkurl{https://doi.org/10.5281/zenodo.25768515}}}
\date{December 29, 2026\releaseDOI}
\begin{document}
\maketitle
\newcommand{\T}{\mathbb T}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\cL}{\mathcal L}
\newcommand{\eps}{\varepsilon}

\begin{abstract}
How much can almost all the spins tell us about the large loops of the triangular lattice Ising model?
Fix \(0\le\beta<(\log 3)/4\), take plus boundary conditions and let the volume grow at most polynomially in \(R\).
Let \(F\) be any \([-1,1]\)-valued function of the entire collection of loops of diameter at least \(R\).
When spins are hidden independently with probability \(R^{-\kappa}\) for some \(\kappa>0\), the variance of the conditional mean of \(F\) given the visible spins decays polynomially in \(R\).
The same bound holds given all Fortuin--Kasteleyn bonds with each nonwired cluster color hidden independently with the same probability.
We prove both estimates for the full record of large minus clusters and obtain polynomial decorrelation under heat bath at a time tending to zero.
The proof controls the cost of exploring these clusters after random spins have been fixed, by induction on the radii of surrounding circuits.
For vacant-boundary honeycomb \(O(1)\) loops with \(1/\sqrt{3}<x\le 1\), any annealed weak subsequential limit of the nested ensemble is also the limit in probability of the conditional laws given the bonds.
The argument leaves the annealed limit unidentified.
\end{abstract}

\section{What can be predicted from almost all spins?}

The interfaces of the triangular lattice Ising model are loops on the honeycomb lattice.
For a loop of diameter \(R\) we can ask whether it surrounds a given region, which other large loops lie inside it, or exactly which edges it visits.
We will bound the gain in predicting any bounded function of all the loops of diameter at least \(R\), even when the proportion of hidden spins tends to zero.
The estimate survives a change of observation in which every bond of the Fortuin--Kasteleyn (FK) representation is given and we see almost all cluster colors.

Let \(\T\) be the triangular lattice with unit edges and let \(d\) be its graph distance.
For a finite \(D\subset\T\) fix all spins outside \(D\) to be \(+1\).
In \(D\) take the Ising law \(\mu\) with weight
\[
  \exp\bigg(\beta\sum_{\{i,j\}\in E_D}\sigma_i\sigma_j\bigg),
  \qquad 0\le\beta<\beta_c=\tfrac14\log 3,
\]
where \(E_D\) consists of the nearest-neighbor edges with at least one endpoint in \(D\), each counted once.
The record \(H_R\) lists the vertex sets of all connected components of minus spins of diameter at least \(R/4\).
Here diameter uses \(d\) in the full lattice, including for components in irregular domains.
Put a dual edge across each disagreement, and use Euclidean diameter for the resulting polygonal loops.

Consider two observations with parameter \(h\in[0,1]\).
\begin{itemize}
\item \(Y\) records the set of visible sites and their spins. Independently of the spins, each site of \(D\) is hidden independently with probability \(h\).
\item \(Z\) records the entire Edwards--Sokal bond configuration \(\omega\) and a subset of its clusters with their colors. Given the spins, open each edge of \(E_D\) joining equal spins independently with probability \(q=1-e^{-2\beta}\), closing every other edge. Wire the exterior sites together. The wired color is plus. Hide each nonwired cluster color independently with probability \(h\), independently of the spins and bonds.
\end{itemize}

\begin{theorem}\label{thm:main}
Fix \(p\ge 1\) and \(0\le\beta<\beta_c\). There are constants \(\kappa,c,C>0\) depending only on \(p,\beta\) with the following properties.
Let \(R\ge 2\) be an integer, let \(|D|\le R^p\), and let \(F=F(H_R)\) be real with \(|F|\le 1\).
For \(R^{-\kappa}\le h\le 1\),
\begin{align}
  \Var\big(\E[F\mid Y]\big)&\le C R^{-c}, \label{eq:mask}\\
  \Var\big(\E[F\mid Z]\big)&\le C R^{-c}. \label{eq:fk}
\end{align}
If \(\sigma'\) is obtained by independently resampling each nonwired color with probability \(h\) from the fair law, then
\[
 \Cov(F(\sigma),F(\sigma')\mid\omega)\ge 0,\qquad
 \E\big[\Cov(F(\sigma),F(\sigma')\mid\omega)\big]\le C R^{-c}.
\]
For stationary single-site heat-bath dynamics \((\sigma_s)_{s\ge 0}\) with rate one per site of \(D\),
\begin{equation}\label{eq:hb}
 0\le \Cov(F(\sigma_0),F(\sigma_s))\le C R^{-c}
 \qquad(s\ge R^{-\kappa}).
\end{equation}
All these assertions also hold whenever \(F\) is a \([-1,1]\)-valued function of the entire collection of dual loops of diameter at least \(R\).
One may interchange the two signs throughout, including on the exterior.
\end{theorem}

For either observation the variance on the left is exactly the reduction in mean square error when the optimal constant prediction is replaced by the conditional mean.
The constants are uniform over tests fixed before observation. There is no maximization over tests after seeing the data.
The record also decides simultaneous minus connections in prescribed subgraphs between sets at \(d\)-distance at least \(R/4\).
Every witnessing path belongs to a listed component, so one can check the connections in the subgraphs on the listed sites.
This includes minus paths that obstruct plus crossings.

\begin{corollary}\label{cor:limit}
Suppose \(D=D_N\) has diameter \(O(N)\). Scale the loops by \(1/N\) and keep all levels of nesting.
Along any deterministic subsequence on which the unconditional law converges weakly in the matching metric of Section~\ref{sec:limit}, the conditional law given \(\omega\) converges in probability to the same limit.
This also holds given \(Z\) with \(h\ge\lceil\sqrt N\rceil^{-\kappa}\), using \(p=5\) in Theorem~\ref{thm:main}.
Along a geometrically growing such subsequence the convergence is almost sure under any coupling across sizes.

If \(\T\setminus D_N\) is connected, the unconditional law before rescaling is the vacant-boundary honeycomb loop \(O(1)\) model on the union of edges bordering the hexagons indexed by \(D_N\), with \(x=e^{-2\beta}\in(1/\sqrt 3,1]\).
\end{corollary}

\paragraph{The scaling question.}
Problem \href{https://openrsi.foundation/openrsi-physics/\#commons/p/PC-008529}{PC-008529} in Physics Commons~\cite{PC} asks for the nested conformal loop ensemble limits of the honeycomb \(O(n)\) model.
At \(n=1\) the predicted dense limit is \(\CLE_6\).
Corollary~\ref{cor:limit} separates identification of the annealed law from the question of how much the random FK partition affects the limit.
The earlier accepted community submission by Bo Chen~\cite{Chen} concerns \(n=2\) and \(1/\sqrt 2\le x\le 1\).
It reports nested \(\CLE_4\) convergence locally for Carath\'eodory approximations and globally for uniform Jordan approximations, together with a Gaussian free field limit for the oriented nesting height.
The dependence on FK data studied here concerns the spin representation at \(n=1\).

\paragraph{The crossing scale.}
For \(0<\beta<\beta_c\), Tassion and Vanneuville~\cite[Definitions 1.1, 1.2, 1.4, Theorems 1.3, 1.6 and Remark 1.5]{TV} prove sharp heat-bath noise sensitivity of the left-to-right plus crossing of a rhombus of size \(n\) in the concentric rhombus of size \(2n\) with free boundary.
With \(\alpha_n\) the alternating four-arm probability of their Definition 1.4, their scale is \(\eps_n=(n^2\alpha_n)^{-1}\).
The covariance vanishes for \(s_n/\eps_n\to\infty\) and tends to the full variance for \(s_n/\eps_n\to0\).
For that monotone test one can also bound the prediction variance using the sites untouched by the dynamics, as we explain in Section~\ref{sec:untouched}.
Theorem~\ref{thm:main} gives a polynomial scale for arbitrary functions of the large components with fixed exterior, including nonmonotone functions.
We do not obtain a sharp threshold for this class.

\paragraph{Independent spins and dependent observations.}
At \(\beta=0\), observations of independently selected spins amount to independent random site parameters taking the values \(0,1/2,1\), according as a minus spin is seen, a site is hidden, or a plus spin is seen.
In this case Pei~\cite[Theorem 1.1, (3.1) and Section 4]{Pei} gives a stronger relative bound for fixed \(h>0\) on square-integrable tests of large clusters of both colors, without a volume restriction.
In fact, the finite-set proof there bounds the prediction variance by
\[
 C\pi(m)\,\frac{1-h}{h^2}\Var(F)
\]
for clusters of diameter at least \(m\) in the sup norm of lattice coordinates, with \(\pi(m)\) the critical one-arm probability.
Indeed \(4\) times the variance of a site parameter is \(1-h\).
Taking \(m=\lfloor R/8\rfloor\) for large \(R\) suffices since \(d\) is at most twice the coordinate sup distance.
Polynomial one-arm decay already permits \(h\) to decay as a small inverse power.
At \(\beta=0\) the FK clusters in \(D\) are singletons and the heat bath independently refreshes each spin with probability \(1-e^{-s}\) by time \(s\).
For this value of \(h\) the prediction variance equals the heat-bath covariance, by taking two independent completions of the visible spins.

For \(0<\beta<\beta_c\), the unobserved spins still interact.
The observation density may approach one, well outside the sparse observation regime of Galicza and Pete~\cite[Section 1.2 and Theorem 1.10]{GP}.
In their divide-and-color bound~\cite[Theorem 6.3, (6.14)]{GP}, the fraction of variance explained by the partition itself appears as a separate term.
Here \eqref{eq:fk} bounds the absolute variance explained even when most colors accompany the partition.
Ahlberg, Griffiths, Morris and Tassion~\cite[Theorems 1.1--1.2 and Sections 2--4]{AGMT} combine concentration of crossing probabilities over the random geometry with noise sensitivity under color resampling in Voronoi percolation.
Here the random geometry is a dependent FK partition.
Feng~\cite[Conjecture 1.1, (2), (9)--(11) and Sections 2.4, 2.6]{Feng} uses the graph obtained by contracting FK clusters in a heuristic derivation of Cardy's formula for free-boundary spins.
We will obtain concentration for deterministic tests without a homogenization assumption.

\paragraph{Proof idea.}
Reveal spins at independent exponential times.
The derivative of the prediction variance is the expectation of a sum of squared regressions on the next spin.
A covariance estimate uniform under further conditioning bounds this sum up to a constant by the largest conditional probability of querying a site in an exploration that determines \(F\).
We use the randomly shifted grid of~\cite[Section 4]{Pei}.
A query far from the grid requires a long minus path.
To bound its probability after the observations, we first need enough surrounding annuli where a plus circuit still has a positive conditional probability.
The key is that the circuit indicator at a smaller radius is itself a test of large components with signs reversed.
Induction on radius controls its prediction variance. A covering by balls at the smallest radius in use then controls the maximum query probability simultaneously over all sites.
We finish by simulating the FK observation from a slightly denser set of visible spins and comparing the cost of hiding spins to the heat-bath Dirichlet form.

\section{From components to loops}\label{sec:geometry}

Every triangular face has zero or two disagreements.
The dual edges across disagreements therefore form a finite collection of vertex-disjoint simple cycles.
Follow one such cycle. The minus sites incident to two consecutive dual edges coincide or are adjacent, since both lie on the intervening triangular face.
Thus one minus component borders the cycle along its entire length.
Every point of a dual edge is within Euclidean distance one of the corresponding minus site.
A cycle of diameter at least \(R\) must therefore border a minus component of graph diameter at least \(R-2\).

Conversely, given the sites of one minus component, all edges leaving it are disagreements.
Their duals give the complete cycles bordering this component by the preceding observation.
Consequently \(H_R\) determines every loop of diameter at least \(R\) for \(R\ge 4\), even at the physical boundary.
For smaller \(R\) all the required upper bounds follow by increasing \(C\), and the positivity arguments below apply to arbitrary tests.

Let \(\Omega_D\) consist of all honeycomb edges bordering the hexagons of \(D\).
When \(\T\setminus D\) is connected, every family of disjoint cycles on \(\Omega_D\) comes from exactly one spin configuration.
Assign signs by the parity of the number of enclosing cycles, starting from plus at infinity.
Adjacent spins disagree exactly across occupied edges. Two adjacent exterior sites have no separating edge in \(\Omega_D\), so connectedness keeps all exterior signs plus.
The disagreements and the sign at infinity force the assignment.
Each disagreeing edge costs a factor \(e^{-2\beta}\) relative to an agreeing one.
Thus the probability of a family of total length \(k\) is proportional to \(x^k\) with \(x=e^{-2\beta}\).
This proves the loop-law assertion of Corollary~\ref{cor:limit}.
If \(D\) has holes, the spin law pins their signs too, and the probabilistic bounds still apply.

\section{Estimates uniform under conditioning}

\subsection{Spin and edge comparisons}

A pin fixes a spin at a specified value. Removing pinned sites leaves external fields at their neighbors.
The probability of plus in a spin heat-bath update is increasing in every neighboring spin and in the field.
Coupling finite chains by common uniforms and passing to equilibrium proves monotonicity in fields and boundary signs. Extra plus pins are allowed by taking a field to infinity.
Differentiating a spin mean in a field gives the corresponding covariance, which is therefore nonnegative.

We recall the Edwards--Sokal representation~\cite{ES} to justify the comparisons in the couplings and the conditional coloring used later.
Allow edge-dependent couplings \(J_e\ge 0\) in the exponent and put \(q_e=1-e^{-2J_e}\).
Given the spins, use the independent bond choices of Section~1 with these parameters.
A closed edge has weight \(e^{-J_e}\) regardless of its endpoint spins, and an open edge has weight \(e^{J_e}q_e\) times the equality indicator.
Hence conditional on the bonds, all components apart from the wired one have independent fair colors, while the wired one has its prescribed sign.
In free boundary there is no wired component.
Summing out the spins yields the product of the Bernoulli edge weights times two per nonwired component, up to normalization.

The conditional opening probability of \(e\) given the other bonds is \(q_e\) if its endpoints are already connected, including via the wiring, and \(q_e/(2-q_e)\) otherwise.
This follows by counting the change in components.
The probability is increasing both in \(q_e\) and in the other bonds.
Coupling single-edge heat baths thus gives monotonicity of connection probabilities when couplings increase.
All finite chains used for comparison are irreducible for strictly interior parameters, and zero couplings follow by continuity.
By the coloring rule the free two-point function is a connection probability, and the plus-boundary magnetization is the probability of connection to the wiring.
This proves the needed ferromagnetic comparisons, including adding edges by raising their parameters from zero.

\subsection{A summable kernel}

\begin{lemma}\label{lem:kernel}
There are constants \(C_0\ge 1\), \(c_0>0\) depending only on \(\beta\) such that, under either exterior sign and any further pinning, for all unpinned \(i,j\),
\begin{equation}\label{eq:kernel}
\begin{aligned}
 0\le\Cov(\sigma_i,\sigma_j)&\le K(i,j):=C_0e^{-c_0d(i,j)},\\
 \chi:=\sup_{i\in\T}\sum_{j\in\T}K(i,j)&<\infty,\qquad
 \Var(\sigma_i)\ge v:=\operatorname{sech}^2(6\beta).
\end{aligned}
\end{equation}
The covariance upper bound holds for arbitrary external fields on the remaining sites.
\end{lemma}

\begin{proof}
For \(0<\beta<\beta_c\), the plus infinite-volume state has zero magnetization by Cimasoni and Duminil-Copin~\cite[Section 1.1, Theorem 1.1 and Example 3]{CD}.
We give locators in the cited arXiv editions. Example 3 is Example 1.5 in the journal.
The triangular lattice is a locally finite nondegenerate doubly periodic plane graph with disc faces.
The weight in their criterion is \(t=\tanh\beta\). Their homogeneous equation \(1+t^3=3t+3t^2\) gives \(\beta_c=(\log 3)/4\).
Choose \(\beta<\beta'<\beta_c\). Throughout a neighborhood of the periodic weights all edge weights lie in \((0,\tanh\beta')\).
The plus magnetization there lies between zero and the homogeneous plus magnetization at \(\beta'\) by the bond comparison.
It therefore vanishes throughout that neighborhood, as required in~\cite[Theorem 4.4(i)]{CD}.
The latter theorem gives exponential decay of the plus two-point function. Euclidean and graph distances are comparable here.

Spin reversal gives equality of all one-site marginals of the infinite-volume plus and minus laws.
In an ordered coupling, obtained by taking a limit of the finite couplings, the two spins then agree almost surely at each site and hence simultaneously on the countable lattice.
This gives uniqueness by comparison with the extremal laws.
At \(\beta=0\) uniqueness and decay follow directly from independence.

After removing pins, apply Ding, Song and Sun~\cite[Corollary 1.3, (1.4)]{DSS} on the remaining finite graph.
They bound the covariance in arbitrary fields by the free zero-field two-point function.
Adding edges and passing to a free exhaustion bounds this in turn by the unique infinite-volume two-point function.
The symmetric kernel is summable since balls grow quadratically.
For the variance lower bound, condition on every other spin. The absolute local field is then at most \(6\beta\), so even this conditional variance is at least \(v\).
\end{proof}

\subsection{A circuit with a fixed inner boundary}

Write \(B_r(z)=\{w:d(w,z)\le r\}\), and omit \(z\) at the origin.
Define
\[
 W_r=B_{4r}\setminus B_{\lfloor r/4\rfloor},
 \qquad A_r=B_{2r}\setminus B_{\lfloor r/2\rfloor}.
\]
Let \(C_r\) be the event that a simple plus circuit in \(A_r\) encloses \(B_{\lfloor r/2\rfloor}\).
Write \(\mu^-_W\) for the Ising law on \(W\) with every exterior site fixed to minus.

\begin{lemma}\label{lem:circuit}
There are \(a\in(0,1/4]\) and an integer \(r_0\ge128\) such that
\begin{equation}\label{eq:circuit}
 \mu^-_{W_r}(C_r)\ge 2a \qquad (r\ge r_0).
\end{equation}
\end{lemma}

\begin{proof}
Use the spin theorem of Duminil-Copin, Glazman, Peled and Spinka~\cite[p.~4, (2) and Theorem 5, P2 implies P5]{DGPS}.
At \(n=1\) their spin weight is \(x\) per disagreement on edges meeting the domain, exactly our convention, and \(nx^2\le1\) even at \(\beta=0\).
Equality of the plus and minus limits proved above is P2.
Thus for their triangular graph balls \(\Lambda_r\), the probability under \(\mu^-_{\Lambda_{2r}}\) of a plus circuit surrounding \(\Lambda_r\) in \(\Lambda_{2r}\) is at least a constant \(b>0\) for every integer \(r\ge1\).
For large \(r\) this implies \(C_r\), even allowing contact with the boundary of \(\Lambda_r\), since \(\Lambda_r\) contains \(B_{r-1}\) and \(\Lambda_{2r}\subset B_{2r}\).
A surrounding walk with repetitions can be split into simple cycles, one enclosing the center by winding number. The connected smaller ball disjoint from that cycle lies inside it.
By comparison with minus boundary, \(\mu^-_{B_{4r}}(C_r)\ge b\).

It remains to fix the sign in the inner hole.
Condition first on any signs in \(B_{\lfloor r/4\rfloor}\) and compare with all minus there.
Only \(O(r)\) fields on \(W_r\) change, each by at most \(12\beta\), at distance at least \(\lfloor r/2\rfloor-\lfloor r/4\rfloor\) from \(A_r\).
Along the linear interpolation of these fields the derivative of the mean at \(j\) with respect to the field at \(i\) is \(\Cov(\sigma_i,\sigma_j)\).
By Lemma~\ref{lem:kernel} every marginal on \(A_r\) thus changes by at most \(Cr e^{-cr}\).
In the ordered coupling the probability of any discrepancy there is at most \(Cr^3e^{-cr}\) by a union bound.
Averaging the original signs in the hole shows that fixing them loses at most this much in circuit probability.
Choose \(r_0\) large enough to leave at least \(b/2\) and take \(a=b/4\).
\end{proof}

\section{Exploration after random observations}\label{sec:derivative}

Give each site an independent exponential reveal time of rate one, independent of \(\sigma\).
At time \(t\), write \(S\) for the revealed sites, \(Y_t=(S,\sigma_S)\) for the observation, and \(\nu\) for the conditional law given \(Y_t\).
The hidden probability is \(e^{-t}\).
For a fixed exterior sign put
\[
 V_{D,F}(t)=\Var\big(\E[F\mid Y_t]\big).
\]
The following identity is the continuous-time version of the coordinate calculation of Chen and Eldan~\cite[Sections 2.1.1, 2.4.1, Claim 22, (13) and the calculation after (15)]{CE}.
For a fixed current set \(S\), adding an unobserved site \(i\) changes the conditional mean by
\[
 \E_\nu[F\mid\sigma_i]-\E_\nu F
 =\frac{\Cov_\nu(F,\sigma_i)}{\Var_\nu(\sigma_i)}
     (\sigma_i-\E_\nu\sigma_i),
\]
since \(\sigma_i\) has two values.
Averaging its square over the next spin and the current values gives the increase in prediction variance.
The set process is finite and each remaining site has jump rate one, so
\begin{equation}\label{eq:derivative}
 V'_{D,F}(t)=\E\sum_{i\notin S}
            \frac{\Cov_\nu(F,\sigma_i)^2}{\Var_\nu(\sigma_i)} .
\end{equation}
All such sums run over sites of \(D\).

Given \(Y_t\), suppose an algorithm determines \(F\) by adaptively querying unobserved sites, with an independent random seed.
A queried site need never be queried twice.
Let \(\Delta=\Delta(Y_t)\) be the maximum, over unobserved sites, of their query probabilities under \(\nu\) and the seed, with zero for an empty maximum.

\begin{lemma}\label{lem:query}
For every such algorithm and every \(F\) bounded in absolute value by one,
\begin{equation}\label{eq:query}
 V'_{D,F}(t)\le \frac{\chi^2}{v^2}\E[\Delta\Var_\nu(F)]
 \le \frac{\chi^2}{v^2}\E\Delta .
\end{equation}
\end{lemma}

The product-measure analogue of the estimate on squared covariances is the level-one case of Schramm and Steif~\cite[Theorem 1.8 and Section 2.2]{SS}.
The decision-tree inequality of Duminil-Copin, Raoufi and Tassion~\cite[Theorem 1.1, (3)]{DRT} bounds the variance of an increasing test using revealments and unsquared covariances.
Here we need an upper bound on a sum of squares for an arbitrary test.

The martingale argument below is closely related to Xu's adaptive bound for total magnetization~\cite[Theorem 4.1, (1), pp.~4--5]{Xu}, which combines a single-site influence comparison with squared correlation row sums along the query history.
Chuhang Ding~\cite[Proposition 4.1]{Ding} treats prescribed sets with fields and pins, and Dudas~\cite[Theorem 1.1 and Corollary 1.2]{Dudas} treats prescribed observations for positive linear statistics in zero field.
We apply the martingale estimate to arbitrary signed linear combinations and use duality against the test determined by the algorithm.

\begin{proof}
Fix the observations. For \(X=\sum_{j\notin S}u_j\sigma_j\), follow the martingale of conditional expectations of \(X\) along the query history, disclosing the entire independent seed first.
At each step the conditional spin law is \(\nu\) with just the queried values fixed, since all choices are functions of the seed and past answers.
If the next query is \(i\) and the past is \(\mathcal A\), the conditional mean square increment is
\[
 \frac{\Cov(X,\sigma_i\mid\mathcal A)^2}{\Var(\sigma_i\mid\mathcal A)}
 \le v^{-1}\bigg(\sum_{j\notin S}K(i,j)|u_j|\bigg)^2
\]
by the binary regression formula and \eqref{eq:kernel}.
Previously queried spins contribute zero covariance.
Sum the orthogonal increments, setting them to zero after stopping. Each row on the right is used with probability at most \(\Delta\).
By weighted Cauchy--Schwarz and symmetry,
\[
 \sum_i\bigg(\sum_j K(i,j)|u_j|\bigg)^2
 \le \chi \sum_{i,j}K(i,j)u_j^2
 \le \chi^2\sum_j u_j^2.
\]
Since \(F\) is known from the final history, replacing \(X\) by its conditional expectation given that history preserves its covariance with \(F\).
Consequently
\[
 \Cov_\nu(F,X)^2\le \Var_\nu(F)\,\Delta\,\chi^2v^{-1}\sum_j u_j^2.
\]
The supremum of the left side over unit vectors \(u\) is \(\sum_{i\notin S}\Cov_\nu(F,\sigma_i)^2\).
Dividing by the variance lower bound \(v\) in \eqref{eq:derivative} proves \eqref{eq:query}.
\end{proof}

\section{Circuits at smaller radii control the query probabilities}\label{sec:arms}

Let \(V_r(t)=V_{W_r,\ind_{C_r}}(t)\) with minus exterior on \(W_r\).
Sign reversal gives the same variance for the opposite signs.
For the fixed \(p\) of Theorem~\ref{thm:main}, set
\[
 M=4(p+2),\qquad 2\sqrt{\eps}=64^{-2M},\qquad \eta=a^2\eps .
\]
We first work at a single time \(t\).
Given integers \(r_0\le\ell\le R\), write \(U=R/\ell\) and assume
\begin{equation}\label{eq:shellhyp}
   V_r(t)\le\eta\qquad\text{for every integer }\ell\le r<R .
\end{equation}
The upper endpoint is excluded. This is what will allow induction in \(R\).

\subsection{Two conditional estimates on an annulus}

Take an arbitrary \(D\) with plus exterior.
Mark each site revealed by time \(t\), extending the independent marks to sites outside \(D\) with their deterministic plus spins. Only finitely many extra marks will be used.
For \(W=z+W_r\), call the annulus good if
\[
 \mu^-_W\big(z+C_r\mid
     \text{marked spins in }W\text{ fixed at their observed values}\big)\ge a .
\]
Here \(z+C_r\) denotes the translated event. The definition uses an auxiliary measure with minus exterior, regardless of the actual signs outside \(W\).

For \(\ell\le r<R\) we have two estimates.
\begin{enumerate}
\item Given all spins and marks outside \(W\), the probability that \(W\) is bad is at most \(\eps\).
Indeed, first sample from \(\mu^-_W\) with its own independent marks.
The conditional circuit probability has mean at least \(2a\) by \eqref{eq:circuit} and variance at most \(a^2\eps\) by \eqref{eq:shellhyp}.
Chebyshev's inequality gives the bound in this auxiliary experiment.
For a fixed set of marks, badness is decreasing in the marked signs.
The actual law in \(W\) conditional on its exterior dominates \(\mu^-_W\) before observing the marks.
Its exterior signs are at least minus, and any extra fixed sites of \(W\setminus D\) are plus.
The marks inside \(W\) are still independent. Averaging over them transfers the bound.
\item Given all marks and marked values and also all spins outside a good \(W\), the conditional probability of \(z+C_r\) is at least \(a\).
This time compare the two measures \emph{after} fixing the same marked signs in \(W\).
The actual law again has only extra plus constraints and an exterior at least minus, so it dominates the pinned auxiliary law.
\end{enumerate}
Both estimates apply when the annulus crosses the boundary of \(D\) or meets a hole.
For any \(j\) specified disjoint annuli the probability that all are bad is at most \(\eps^j\), by iterating the first estimate.
Once all observations have been fixed, the probability of avoiding the circuits in any \(j\) good disjoint annuli is at most \((1-a)^j\), by iterating the second.
The events on the other annuli are measurable outside the annulus being treated at each step.

\subsection{Simultaneous bounds on long minus paths}

For \(U\) sufficiently large let \(m=\lfloor\sqrt{R\ell}\rfloor\).
At a chosen center \(z\) use radii
\[
 r=64^j\ell,\quad j\ge0,\qquad r\le m/32 .
\]
The annuli \(z+W_r\) are disjoint because the next inner radius is \(16r\) and the current outer one is \(4r\).
All radii satisfy \eqref{eq:shellhyp}.
Since \(m\ge\sqrt{R\ell}/2\), their number \(J\) is at least \((\log U)/(2\log 64)-1\).
The probability that fewer than half are good is at most
\[
 2^J\eps^{J/2}\le 64^{2M} U^{-M}.
\]

For \(v\in D\), let \(E_v\) be the event of a minus path starting within distance one of \(v\) and reaching a site at distance at least \(m\) from \(v\).
When at least half the annuli are good, simultaneously for every \(v\in B_{\ell/8}(z)\cap D\) we have
\begin{equation}\label{eq:arm}
 \nu(E_v)\le (1-a)^{J/2}\le C U^{-\xi},
 \qquad \xi=\frac{-\log(1-a)}{4\log 64}>0 .
\end{equation}
Indeed, for each radius in use the start lies in \(B_{\lfloor r/2\rfloor}(z)\), since \(\ell/8+1\le\lfloor r/2\rfloor\).
The end lies outside \(B_{2r}(z)\) since \(m-\ell/8>2r\).
The graph ball is the lattice part of a convex hexagon.
A path between these sites must meet a surrounding circuit, and in the planar triangular lattice it must share a vertex with it.
A minus path thus requires absence of every one of the plus circuits.
The extra marks outside \(D\) give no information about the unobserved spins, so \(\nu\) is unchanged by them.

Cover \(D\) by balls of radius \(\ell/8\) around \(N_0\) chosen centers.
The simultaneous estimate fails with probability at most \(C N_0 U^{-M}\).
For arbitrary \(D\) we can take \(N_0=|D|\).
If \(D\subset B_{4R}(w)\), choose a maximal subset of \(D\) with mutual distances greater than \(\ell/8\).
The balls of radius \(\lfloor\ell/32\rfloor\) about its sites are disjoint in \(B_{5R}(w)\), each with at least \(c\ell^2\) sites.
Thus \(N_0\le C U^2\). This choice, at the smallest retained scale \(\ell\), is important when \(R/\ell\) is bounded independently of \(R\).

\subsection{The grid exploration}

\begin{lemma}\label{lem:grid}
Under \eqref{eq:shellhyp}, for every finite \(D\) with plus exterior and \(|F(H_R)|\le1\),
\begin{equation}\label{eq:grid}
 V'_{D,F}(t)\le C_1\big(U^{-\theta}+N_0 U^{-M}\big),
 \qquad \theta=\min\{1/2,\xi\}.
\end{equation}
Here \(C_1\) depends only on \(p,\beta\) and \(N_0\) is the number of centers above.
\end{lemma}

\begin{proof}
For large \(U\) use coordinates \(i,j\) in a triangular basis at angle \(\pi/3\).
Each step changes either coordinate by at most one, and \(d\le|\Delta i|+|\Delta j|\).
As in~\cite[Section 4]{Pei}, choose an independent uniform residue in each coordinate modulo \(L=\lfloor R/32\rfloor\).
Inspect all sites of \(D\) on either family of grid lines with these residues.
Starting at their minus sites, explore every minus component meeting the grid to completion by inspecting the neighbors of each discovered minus site.
Read already observed values for free and never query a site twice.
Each component of diameter at least \(R/4\) spans a coordinate interval of length at least \(R/8\) and thus meets the grid. The exploration determines \(H_R\).

If \(v\) is queried, either some coordinate of \(v\) lies within \(m+2\) of a selected line in that coordinate or \(E_v\) holds.
In the second case a minus neighbor that led to the query has a minus path back to the grid line from which its component was explored.
The first alternative costs at most \(C(m+2)/R\le C U^{-1/2}\) by the independent shifts.
For the second, \eqref{eq:arm} controls all sites at once outside the exceptional observations.
This passage from conditional path estimates to small query probabilities has a precedent in the Voronoi setting~\cite[Section 4, Lemma 4.5]{AGMT}.
Here we can take the maximum over sites before averaging the observations, including the extra exterior marks.
On the exceptional observations bound \(\Delta\) by one.
Applying \eqref{eq:query} gives \eqref{eq:grid}.
For bounded \(U\), \eqref{eq:query} alone with \(\Delta\le1\) suffices upon enlarging \(C_1\).
\end{proof}

\section{Induction up to logarithmic observation time}\label{sec:induction}

By sign reversal, Lemma~\ref{lem:grid} applies to the record of large plus components with minus exterior.
In particular it applies to \(C_R\) on \(W_R\).
The convex hull of a circuit enclosing \(B_{\lfloor R/2\rfloor}\) contains this ball, so its span along a lattice coordinate is at least \(2\lfloor R/2\rfloor\).
The containing component is therefore listed, and its vertex set suffices to check for the circuit inside \(A_R\).

Choose \(B\ge1\) below and let \(\ell(t)=\lceil r_0 e^{Bt}\rceil\).
We claim that
\begin{equation}\label{eq:induction}
 V_R(t)\le\eta\qquad\text{whenever }R\ge\ell(t).
\end{equation}
Proceed by strong induction on integer \(R\), with the claim vacuous for \(R<r_0\).
Fix \(R\) and \(t\) with \(R\ge\ell(t)\).
For every \(u\in[0,t]\), the induction hypothesis at strictly smaller radii supplies \eqref{eq:shellhyp} at time \(u\) with \(\ell=\ell(u)\).
For \(W_R\) we have \(N_0\le C U^2\) and \(M-2\ge\theta\).
Thus \eqref{eq:grid} gives
\[
 V'_R(u)\le C_2(\ell(u)/R)^\theta
\]
with \(C_2\) independent of \(B\), also when \(\ell(u)=R\).
Since \(V_R(0)=0\) and \(\ell(u)\le2r_0e^{Bu}\), integration gives
\[
 V_R(t)\le \frac{2^\theta C_2}{B\theta}
                  \left(\frac{r_0e^{Bt}}{R}\right)^\theta .
\]
Fix \(B\) so large that \(2^\theta C_2/(B\theta)\le\eta\).
This proves \eqref{eq:induction} without any assumption on the variance at the current radius.

For general \(|D|\le R^p\), let \(0\le t\le(\log R)/(2B)\).
For all large \(R\) and \(0\le u\le t\) we have \(\ell(u)\le2r_0\sqrt R\le R\).
Now \eqref{eq:induction} supplies \eqref{eq:shellhyp} and we may take \(N_0\le R^p\).
For \(b>0\) we have \(\int_0^t(\ell(u)/R)^b\,du\le (2r_0)^b R^{-b/2}/(Bb)\).
Integrating \eqref{eq:grid} for \(b=\theta,M\) gives
\begin{equation}\label{eq:sitebound}
 V_{D,F}(t)\le C_3\big(R^{-\theta/2}+R^{p-M/2}\big)
             \le C_4 R^{-\theta/2}.
\end{equation}
Here \(p-M/2=-p-4\).
Increasing \(C_4\) for bounded radii proves \eqref{eq:mask} for \(h\ge R^{-\kappa_0}\) with \(\kappa_0=1/(2B)\).

\section{Seeing the bonds and almost all colors}\label{sec:colors}

The FK partition depends on the spins, so an estimate conditional on a fixed partition would still leave the fluctuation of the conditional mean over partitions.
We produce the observation \(Z\) directly from a site observation with hidden probability \(\lambda h\), where
\[
 q=1-e^{-2\beta},\qquad \lambda=(1-\sqrt q)^6>0 .
\]

\subsection{Simulating the observation}

For each incidence \((i,e)\) of an endpoint of an edge \(e\in E_D\), draw an independent Bernoulli mark of parameter \(\sqrt q\).
An edge is a candidate if both its incidence marks are one.
Candidate events are independent across edges, even for edges meeting at a vertex, and each has probability \(q\).
Open exactly the candidates whose endpoints have equal spins.
This gives the joint spin and bond law of Section~1.

At each \(i\in D\) add an extra mark with probability \(1-h\), independently across sites and of all other variables.
All incidence marks were also independent of the spins.
Call \(i\) visible if at least one of its six incidence marks or its extra mark is one.
The indicators use disjoint sets of marks and are independent, with hidden probability \(\lambda h\).

Given only the visible set and the spins there, regenerate the marks as follows.
At each \(i\in D\) draw its seven marks from their product law conditioned on whether at least one is one, as specified by visibility.
Do this independently across sites. Draw the exterior incidence marks independently from their original law.
This is the exact conditional distribution, since the site groups are independent and the marks were independent of the spins.
Only conditioning events of positive probability arise, also for \(q=0\) or \(h=1\).
Every candidate has both endpoint spins known, counting the deterministic exterior spins.
Consequently no hidden sign is needed to decide the bonds.
All extra-marked sites and their spins are available as well.

At the lexicographically first site of each nonwired cluster use the extra mark to decide whether to report its color.
Given \(\omega,\sigma\), these choices are independent with retention probability \(1-h\), since the representatives are determined by \(\omega\) and the extra marks played no part in forming \(\omega\).
This yields exactly \(Z\).
Thus in this coupling \(F,Y_{-\log(\lambda h)},Z\) form a Markov chain in the indicated order.
By \(L^2\) contraction and \eqref{eq:sitebound},
\[
 \Var(\E[F\mid Z])\le V_{D,F}(-\log(\lambda h))\le C_4 R^{-\theta/2}
 \qquad\text{if }\lambda h\ge R^{-\kappa_0}.
\]
The condition holds for all large \(R\) if \(h\ge R^{-\kappa_0/2}\).
This proves \eqref{eq:fk} after enlarging the constant at small radii.
The same argument allows the extra-marked site values themselves to be reported with the bonds.

\subsection{Resampling conditional on the bonds}

In the representation of Section~3, given \(\omega\) the colors off the wired component are independent fair signs.
Thus two independent completions given \(Z\) keep the reported colors and fill in the rest independently.
This has the joint law of \(\sigma,\sigma'\) in Theorem~\ref{thm:main}.
Their means for \(F\) given \(\omega\) are both \(\E[F\mid\omega]\), and
\[
 \Cov(F(\sigma),F(\sigma')\mid\omega)
   =\Var(\E[F\mid Z]\mid\omega)\ge 0 .
\]
By total variance,
\[
 \Var(\E[F\mid Z])=\Var(\E[F\mid\omega])
      +\E\big[\Cov(F(\sigma),F(\sigma')\mid\omega)\big].
\]
This proves the asserted averaged bound. Taking \(h=1\) gives prediction from the bonds alone.

\subsection{A comparison for increasing tests}\label{sec:untouched}

We explain what the sharp crossing result in~\cite{TV} already implies in its free-boundary setting.
This comparison is independent of the proof of \eqref{eq:mask}.
For an increasing test \(f\) of a finite ferromagnet, condition on the schedule of all rate-one clocks up to time \(s\) and on the initial spins of the untouched set \(U\).
The conditional initial law is the Gibbs law with these pins.
Every scheduled update preserves it and maps increasing functions to increasing functions by monotone coupling.
Consequently the conditional covariance of the two endpoint tests is nonnegative by the FKG inequality~\cite[Proposition 1, (2.1)]{FKG} applied to \(f\) and the product of the scheduled kernels acting on \(f\).
Indeed the ferromagnetic weight with fields and pins is log-supermodular, as is seen edge by edge.
Both conditional means equal \(\E[f\mid U,\sigma_U]\).
Total covariance gives
\[
 \Var(\E[f\mid U,\sigma_U])\le \Cov(f(\sigma_0),f(\sigma_s)).
\]
Each site belongs to \(U\) independently with probability \(e^{-s}\).
For the free crossing in~\cite[Theorem 1.6]{TV}, the right side vanishes whenever \(s/\eps_n\to\infty\).
The left side is exactly the spin prediction variance with hidden probability \(1-e^{-s}\).

The incidence construction works in a free domain by supplying independent dummy marks for the missing incidences at every boundary site and leaving all clusters unwired.
Taking \(s=-\log(1-\lambda h)\) gives vanishing FK prediction variance for that crossing whenever \(h/\eps_n\to\infty\), for \(0<\beta<\beta_c\).
This deduction uses the ordering of the test.
Functions of the shapes and nesting of all large loops need have no such ordering.

\section{From hidden sites to heat bath}\label{sec:dynamics}

In \(L^2(\mu)\), let \(P_A\) denote conditional expectation on the spins of \(A\subset D\). The positive heat-bath generator is
\[
 L=\sum_{i\in D}(I-P_{D\setminus\{i\}}).
\]
For an independent hidden set \(H\) of density \(h=R^{-\kappa_0}\) put \(M_h=\E_H P_{D\setminus H}\).
This averaged projection is a positive contraction, as in the independent-mask argument of~\cite[Theorem 2.1, (2)]{Ding}.
For \(f=F-\E F\), orthogonality of each projection gives
\[
 \langle f,M_h f\rangle=\Var(\E[F\mid Y])\le C_4 R^{-\theta/2},
 \qquad \|f\|_2^2\le 1 ,
\]
by \eqref{eq:sitebound}.

\begin{lemma}\label{lem:form}
Fix a positive integer \(K_*\) with \((K_*+1)\kappa_0\ge p+2\).
There is a constant \(C_*\) depending only on \(K_*,\beta\) such that for every \(g\in L^2(\mu)\),
\begin{equation}\label{eq:form}
 \langle g,(I-M_h)g\rangle
 \le C_* h\langle g,Lg\rangle+C_* R^{-2}\|g\|_2^2 .
\end{equation}
\end{lemma}

\begin{proof}
The left side is the conditional variance of \(g\) given the visible spins, integrated over those spins and the masks.
If any hidden component has more than \(K_*\) vertices then it contains a connected set of \(K_*+1\) hidden vertices.
A tour of a spanning tree encodes such a set by a walk of length \(2K_*\) from some vertex of \(D\).
Counting these sets by walks gives exceptional probability at most
\[
 |D|\,6^{2K_*}h^{K_*+1}\le 6^{2K_*}R^{-2}.
\]
On each exceptional mask bound the integrated conditional variance by \(\|g\|_2^2\).

Otherwise the hidden components conditional on the visible spins are independent.
Tensorize variance over these components, keeping the others fixed when estimating each component variance.
On a component of at most \(K_*\) sites, at most \(6K_*\) edges enter its energy.
Its law \(\rho\) has density relative to the fair product law \(\rho_0\) between \(e^{-12\beta K_*}\) and \(e^{12\beta K_*}\).
Using the \(\rho_0\)-optimal centering gives \(\Var_\rho(g)\le e^{12\beta K_*}\Var_{\rho_0}(g)\).
Tensorize the latter variance over sites.
At a single site with the other signs fixed, the conditional variance under \(\rho\) is at least \(v\) times the fair two-value variance by \eqref{eq:kernel}.
Changing the integration over other sites back to \(\rho\) costs at most another factor \(e^{12\beta K_*}\).
In total, the component variance is at most \(e^{24\beta K_*}v^{-1}\) times the sum of its integrated single-site conditional variances.
Both tensorizations follow by revealing independent coordinates in order and using conditional Jensen on each martingale difference.
Integrating over visible spins and then averaging over masks counts each site's integrated variance with probability at most \(h\), proving \eqref{eq:form}.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{thm:main}]
For any unit vector \(g\) in the spectral subspace of \(L\) for \([0,R^{\kappa_0/2}]\), \eqref{eq:form} gives
\[
 \langle g,(I-M_h)g\rangle\le C_*(R^{-\kappa_0/2}+R^{-2}).
\]
Split the identity into \(M_h+(I-M_h)\) and use Cauchy--Schwarz for each positive form.
Since both are contractions and \(\|f\|_2\le1\),
\[
 |\langle f,g\rangle|
 \le \langle f,M_h f\rangle^{1/2}+\langle g,(I-M_h)g\rangle^{1/2}.
\]
Taking the supremum over \(g\) and squaring bounds the mass of \(f\) in this spectral subspace by \(C(R^{-\theta/2}+R^{-\kappa_0/2}+R^{-2})\).
No commutation between \(L\) and \(M_h\) is needed.
The covariance in \eqref{eq:hb} is the nonnegative quadratic form \(\langle f,e^{-sL}f\rangle\).
For \(s\ge R^{-\kappa_0/4}\) the remaining spectral mass contributes at most \(\exp(-R^{\kappa_0/4})\).
All bounds thus hold together with
\[
 \kappa=\kappa_0/4,\qquad c=\min\{\theta/2,\kappa_0/2\}.
\]
Section~\ref{sec:geometry} gives the loop assertions, and global spin reversal gives the opposite boundary sign.
\end{proof}

\section{Conditional limits of the nested ensemble}\label{sec:limit}

We adapt the partial matching distance and truncation argument of Pei~\cite[Theorem 1.5(ii) and Section 5.2]{Pei} to the Euclidean plane.
That paper treats independent parameters and obtains a full-plane quenched limit on the triangular lattice.
For two continuous loops take the infimum of their uniform distance over homeomorphisms of the parameter circle, allowing reversal.
For finite collections use partial one-to-one matchings and minimize the largest of the following costs, with the empty maximum set to zero.
A matched pair costs its loop distance and an unmatched loop costs half its diameter.
Compose two partial matchings to obtain the triangle inequality. For a loop that becomes unmatched in the composition, half its diameter is at most the distance to its intermediate partner plus half that partner's diameter.
This follows because half-diameter changes by at most the uniform distance.
Pass to zero-distance equivalence classes and take the metric completion.
Polygonal approximation with rational vertices gives separability.
The one-to-one convention retains multiplicities and every positive size of loop.

\begin{proof}[Proof of Corollary~\ref{cor:limit}]
Let \(\cL_N\) denote the scaled collection, and let \(\Phi\) be real, bounded by one in absolute value and Lipschitz with constant at most one.
Set \(R=\lceil\sqrt N\rceil\).
Discarding loops of unscaled diameter less than \(R\) changes \(\Phi\) by at most \(R/(2N)\).
Since \(|D_N|=O(N^2)\le R^5\) for all sufficiently large \(N\), apply \eqref{eq:fk} with \(p=5\) to the truncated test.
Write \(\mathcal G_N\) for the information in the bonds or in \(Z\) as in the corollary.
By conditional \(L^2\) contraction on the error we get
\begin{equation}\label{eq:limit}
 \E\big|\E[\Phi(\cL_N)\mid\mathcal G_N]-\E\Phi(\cL_N)\big|^2
 \le C\big(R^{-c}+R^2/N^2\big)\le C' N^{-c'}
\end{equation}
for some \(c'>0\), uniformly in the deterministic test.

Suppose the annealed laws converge weakly along a subsequence to a probability law \(\pi\).
Any weak neighborhood of \(\pi\) contains a neighborhood given by finitely many bounded Lipschitz tests.
Indeed one can start with finitely many strict lower bounds on probabilities of open sets \(G\) and approximate each indicator from below by
\[
 \Phi_{G,k}(\mathcal L)=\min\{1,k\,\operatorname{dist}(\mathcal L,G^c)\},
 \qquad k=1,2,\ldots,
\]
taking the constant one for the entire space.
For each fixed test rescale as necessary in \eqref{eq:limit}.
The conditional integrals then converge in probability to their integrals against \(\pi\).
Applying this to the finite list proves convergence in probability in the weak topology.

For the almost sure assertion take all finite unions of balls from a countable base and all positive integers \(k\).
Along a geometrically growing subsequence \eqref{eq:limit} gives summable error probabilities for each fixed test and tolerance, under every coupling.
By Borel--Cantelli there is simultaneous almost sure convergence for this countable family.
Taking \(k\) to infinity gives the open-set lower bound for each finite union, and every open set is an increasing union of such sets.
This proves almost sure weak convergence.
The loop-law identification was proved in Section~\ref{sec:geometry}.
\end{proof}

\paragraph{What remains.}
The estimate is for each fixed test. It gives no total variation bound on exact loop records.
In particular, it does not control sums of microscopic increments depending on the environment along an interface, as in the homogenization step of Feng~\cite[Section 2.4, (17)--(20)]{Feng}.
For \(1/\sqrt 3<x<1\) the argument supplies neither the annealed Cardy formula nor existence and identification of the annealed nested \(\CLE_6\) limit requested in PC-008529.
The estimates exclude \(\beta=\beta_c\), \(x>1\) and loop weights other than \(n=1\).

\section*{AI assistance}
AI tools were used to develop the proofs, search the literature, carry out separate informal checks of the arguments and draft the manuscript. These checks do not constitute peer review or formal verification.

\end{document}